\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}

\title[When wrong starting odds show]{When wrong starting odds show\\ in a person's choices}
\author{Chris Ozols}
\date{December 30, 2026}

\begin{document}

\begin{abstract}
A person starts from wrong probabilities for finitely many states and otherwise reasons correctly: they know the payoffs, read every clue correctly and maximize their expected payoff exactly. All true and believed probabilities are positive, and ties are broken by a common linear rule. An observer who knows the payoffs and the true probabilities can give the person any clue with known chances, but sees only a record of the choice, not what the clue said. Link two states if two neighboring best plans with different records pay differently in both states. We show that the mistake stays hidden from every clue if and only if the ratio of believed to true probability is constant on each group of linked states. Otherwise one clue with three messages exposes it. Now let the person buy one test, independent of the clue in each state, at a price that is the same in every state and lower than the value of the test at some belief. Except for finitely many prices, for every $\eps>0$ there is one clue for which the rate of buying differs from the correct rate for all starting beliefs at distance at least $\eps$ from the truth, by a positive amount that does not depend on $\eps$. If the payoffs are unknown and may depend on the state, it is known that choices alone cannot show wrong probabilities. We prove that they can if there are two actions and such a test with two reports and a flat fee, if the two actions pay differently in some state, and if the observer sees what each clue said and the whole plan that the person chooses, once with and once without the test.
The first two results, as stated in this abstract, have been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Of 100 cards, 36 show the letter A, 24 show B, and 40 are blank. One card is drawn at random. A player guesses A or B and wins one point if the guess is right. Now take a player who believes that the numbers are 18, 12 and 70, and who otherwise reasons correctly. This player gives A and B the odds $3:2$, which is right. A clue about the card multiplies the weights of A, B and blank by factors that are the same for every player. So after every clue this player guesses like one who knows the numbers, and no clue exposes the mistake.

Now we offer a hint for $0.18$ points. It names the letter on the card, and for a blank card it names A or B with equal chances. The hint raises the chance to win from $0.36$ to $0.60$ in the eyes of a player who knows the numbers, and from $0.18$ to $0.30$ in the eyes of the mistaken player. So it is worth $0.24$ points to the first and $0.12$ to the second, and only the first buys it.

We ask when wrong starting odds show in a person's choices, and when they stay hidden whatever clues we give. This matters to anyone who judges beliefs by behavior, for example in experiments: if the choices look right after every possible clue, then either the odds are right or the task cannot show the error. Two facts are known. The beliefs of two people with different starting odds who see the same clue are related by a map that does not depend on the clue~\cite{AC16}. If the payoffs are unknown and may depend on the state, choices alone never show wrong odds~\cite{Lu19}.

\subsection*{The answer}
Section~\ref{sec:model} contains the model with all assumptions. By Theorem~\ref{thm:groups}, a mistake stays hidden from every clue exactly when it keeps the relative probabilities within each group of states that are linked by visible choices. In the example, the guesses link A and B but not the blank card. By Theorem~\ref{thm:price}, a test that is worth its price at some belief links all states, except at finitely many prices, and then a single clue exposes all mistakes of at least a given size by how often the test is bought. In Theorem~\ref{thm:fee} the observer does not know the payoffs, but sees the messages and the choices with and without the test. For two actions, a yes-or-no test with a flat fee, the same in every state, then exposes every mistake if it is worth its fee at some belief.

\subsection*{What was known}
If the message and the chosen plan are both recorded, then Theorem~\ref{thm:groups} follows in a few lines from the map of Alonso and C\^amara~\cite[Proposition~1]{AC16} (Remark~\ref{rem:recorded}). Li and Lin~\cite{LL25} learn a prior from actions by an adaptive binary search in which the signals and the actions are seen. They assume that every state has a unique best action and that not all of these actions are the same. There the prior is the true distribution, and in~\cite{LL26} it may be wrong. Chen et al.~\cite{CLPRS24} use designed signals to detect a different error, a belief that lies between the prior and the correct posterior.

Lu~\cite[Lemma~3]{Lu19} proves that a prior cannot be separated from payoffs that depend on the state, for choices after signals with a known distribution and for choices between menus before the signal, and says that this generalizes a lemma of Karni, Schmeidler and Vind~\cite{KSV83}. Tsakas~\cite[(3)]{Tsa26} states it for choices between acts, and Acerbi, Ma and Vijayakumar~\cite[p.~2]{AMV14} for models of perception. It is also known that a normalized utility that does not depend on the state can help, and Lu describes the work of Sadowski~\cite{Sad13} and Schenone~\cite{Sch16} in this way. The flat fee in Theorem~\ref{thm:fee} has the same role. Rambachan~\cite{Ram24} studies when data on decisions show systematic prediction mistakes, and shows that they are untestable without further assumptions, for example on the utility function. For the decision whether to treat a patient who may or may not have a disease, Pauker and Kassirer~\cite{PK80} show that a test that is worth buying at some probability of the disease is bought between two thresholds, the ``testing'' and the ``test-treatment'' threshold.

\subsection*{Limits of the result}
The person makes no random errors. The proof of Theorem~\ref{thm:price} uses this: for small $\eps$ the clue brings the person close to indifference, and we give no bound for how close. So the theorem says nothing about a person who makes mistakes when two plans are almost equally good. We compare probabilities and do not study how many repetitions are needed to see a difference. The gap that Theorem~\ref{thm:price} guarantees can be small: it is about $0.0025$ in the card example. A difference shows that something is wrong, but not what, since a person with the right odds who misreads clues can also choose differently. The excluded prices cannot be dropped in general (Example~\ref{ex:pairs}). Theorem~\ref{thm:fee} is only about two actions and one yes-or-no test, and the choices without the test cannot be left out (Example~\ref{ex:twostates}). We do not know whether two messages always suffice in Theorem~\ref{thm:groups}.

\section{The model and the theorems}\label{sec:model}

\subsection*{People and plans}
There are $n\ge1$ states. The true probabilities $p=(p_1,\dots,p_n)$ and the believed probabilities $q=(q_1,\dots,q_n)$ are positive and sum to~$1$. We call such vectors \emph{priors}. The \emph{correct person} starts from $p$, and the \emph{mistaken person} starts from $q$. Everything else is the same for both. Let $r=(r_1,\dots,r_n)$ with $r_i=q_i/p_i$, and $D=\diag(r_1,\dots,r_n)$.

A person chooses one of finitely many \emph{plans}. Plan $a$ has a payoff row $u_a\in\R^n$, where $u_{a,i}$ is the expected payoff in state~$i$. A plan can have several steps, such as ``buy the test, then act on its report'', and then its payoff is net of all fees. If plan $a$ is chosen in state~$i$, the observer sees the \emph{record} $z$ with probability $K_a(i,z)$, where $z$ ranges over a finite set. The record can be the plan itself, or only whether a test was bought. Everyone knows the payoffs and the matrices~$K_a$.

Before the choice, the person sees one message $t$ of a \emph{clue}. A clue has finitely many messages, and $E(i,t)$ is the known probability of message $t$ in state~$i$. Given the state and the plan, the payoff and the record are independent of the message. The observer knows $E$, but the message is not recorded. The \emph{weights} of message $t$ are the vector $x^t$ with $x^t_i=p_iE(i,t)$. So $\sum_tx^t=p$, and all finite families of nonnegative vectors with sum $p$ are possible. By Bayes' rule the beliefs after message $t$ are proportional to $x^t$ for the correct person and to $Dx^t$ for the mistaken person.

\subsection*{Choice}
Let $x\cdot h=\sum_ix_ih_i$. With weights $x$, a person chooses a plan for which $x\cdot u_a$ is largest. Ties are broken as follows. Fix a vector $b$ with positive entries such that $b\cdot u_a\ne b\cdot u_d$ whenever $u_a\ne u_d$. Such vectors exist, because finitely many hyperplanes do not cover the positive vectors. Among the best plans, both persons take those with the largest $b\cdot u_a$, and among plans with the same payoff row they take the one that comes first in a fixed order. In other words, ties are broken as if the weights were $x+\eta b$ for a very small $\eta>0$. Let $a(x)$ be the chosen plan and $F(x)=K_{a(x)}$. We have $a(sx)=a(x)$ for $s>0$.

The state and the message are drawn with the true probabilities. So the distributions of the record are, with the weights as row vectors,
\begin{equation}\label{eq:law}
\sum_tx^tF(x^t)\ \text{ for the correct person,}\qquad \sum_tx^tF(Dx^t)\ \text{ for the mistaken person.}
\end{equation}
The clue \emph{exposes} the mistake $q$ if these distributions differ. Otherwise $q$ is \emph{hidden} from the clue.

\subsection*{Groups}
Let $P$ be the set of vectors in $\R^n$ with positive entries. Of all plans with the same payoff row we keep only the first one in the fixed order. A kept plan is \emph{live} if it is strictly better than all other kept plans at some $x\in P$. Two live plans $a,d$ are \emph{neighbors} if at some $x\in P$ both are best and all other live plans are strictly worse. If in addition $K_a\ne K_d$, we call $a,d$ a \emph{visible pair} and the hyperplane $\{x\in\R^n:x\cdot(u_a-u_d)=0\}$ a \emph{visible boundary}. We link two states $i\ne j$ if there is a visible pair $a,d$ with $u_{a,i}\ne u_{d,i}$ and $u_{a,j}\neq u_{d,j}$. The connected components of this graph are the \emph{groups}. A state without links is a group of its own.

\begin{theorem}\label{thm:groups}
{\rm(a)} No clue exposes the mistake $q$ if and only if $r$ is constant on each group.

{\rm(b)} Otherwise there are $x,y\in P$ with $x_i+y_i<p_i$ for all $i$ such that the clue with three messages whose weights are $x$, $y$ and $p-x-y$ exposes the mistake.
\end{theorem}

So a hidden mistake can only change the total probability of each group. In the card example with the guess as the record, the only visible boundary has the normal vector $(1,-1,0)$, and the groups are $\{\text{A},\text{B}\}$ and $\{\text{blank}\}$.

\subsection*{A test with a price}
Now there are finitely many actions $a$ with payoff rows $u_a$ and one test with finitely many reports $\theta$. In state $i$ they have the known probabilities $T(i,\theta)$, independently of the message. The person can act at once, or buy the test for a price $c>0$ that is the same in every state and then act by a rule $f$ from reports to actions. So the plans have the payoff rows
\[
u_a\qquad\text{and}\qquad w_f-c\one,\qquad\text{where } w_{f,i}=\sum_\theta T(i,\theta)\,u_{f(\theta),i}\ \text{ and }\ \one=(1,\dots,1).
\]
The record says only whether the test is bought. The largest value of the test before its price is
\[
V=\max_x\Bigl(\max_fx\cdot w_f-\max_ax\cdot u_a\Bigr),
\]
where $x$ ranges over all probability vectors. For $c\ge V$ buying is never strictly better than acting at once. Let $H$ be the number of visible boundaries, and let $\rho_q(E)$ be the probability, under the true distribution, that a person with prior $q$ buys the test if the clue is~$E$.

\begin{theorem}\label{thm:price}
Let $0<c<V$, and let $c$ be different from all numbers $w_{f,i}-u_{a,i}$. Then $n\ge2$ and $H\ge1$. Put
\[
L=H\bigl(H(n-2)+1\bigr),\qquad\gamma=\frac{\min_ip_i}{2L(L+2)+1}.
\]
For every $\eps>0$ there is a clue $E$ with $2L+1$ messages such that $|\rho_q(E)-\rho_p(E)|\ge\gamma$ for all priors $q$ with $\frac12\sum_i|q_i-p_i|\ge\eps$.
\end{theorem}

The clue depends on $\eps$ but not on $q$, and $\gamma$ depends on neither. For a single $q\ne p$ and the prices in Theorem~\ref{thm:price}, Theorem~\ref{thm:groups} already gives a clue with three messages, because all states are in one group (see Section~\ref{sec:price}). In the card example $V=\frac12$, and the excluded prices are $-1$, $0$ and $1$. For $c=0.18$ we have $H=2$ and $L=6$, so $13$ messages suffice, and $\gamma=0.24/97$.

\subsection*{Unknown payoffs}
Let there be two actions $A$ and $B$ with payoff rows $u_A,u_B$, and one test that says ``yes'' with the known probability $\pi_i$ in state $i$, independently of the message, and ``no'' otherwise. The fee is $c>0$ in every state. With the test on offer, the plans are $A$, $B$, and buying the test with one of the four rules from reports to actions. The observer now knows $p$, the numbers $\pi_i$, and that the fee is the same in every state, but not the payoffs and not~$c$. On the other hand, the observer sees the message and the chosen plan, once with and once without the test on offer. Payoff rows $v_A\ne v_B$ and a real number $c'$ \emph{explain} the choices of the mistaken person after a message with weights $x\in P$ if the following holds in both situations: if the mistaken person has exactly one best plan, then this plan is also a best plan for a correct person with payoffs $v_A,v_B$ and fee~$c'$. We exclude $v_A=v_B$, since all plans then tie if $c'=0$.

\begin{theorem}\label{thm:fee}
Suppose that at some belief buying the test is strictly better for the mistaken person than $A$ and $B$. If $q\ne p$, then there is a clue with finitely many messages such that no $v_A\ne v_B$ and $c'$ explain the choices after all of these messages.
\end{theorem}

The clue depends on $q$ and the payoffs. Without the test, Proposition~\ref{prop:known} gives an explanation.

\section{Boundaries between plans}

Let $a\ne d$ be kept plans and $h=u_a-u_d$. For $x\ne0$ with nonnegative entries and small $\eta>0$, the number $(x+\eta b)\cdot h$ has the sign of $x\cdot h$ if this is not zero, and otherwise the sign of $b\cdot h\ne0$. Hence
\begin{equation}\label{eq:eta}
a(x)\text{ is strictly better than all other kept plans at }x+\eta b\in P\text{ for all small }\eta>0 .
\end{equation}
In particular, only live plans are chosen. A message with $x^t=0$ never occurs and adds $0$ to~\eqref{eq:law}.

\begin{lemma}\label{lem:sides}
If $x,y\in P$ lie strictly on the same side of every visible boundary, then $F(x)=F(y)$.
\end{lemma}

\begin{proof}
Let $\mathcal T$ be the finite set of hyperplanes $\{x\cdot(u_a-u_d)=0\}$ for live plans $a\ne d$. By~\eqref{eq:eta} we can move $x$ and $y$ slightly such that $F(x)$, $F(y)$ and the sides do not change and the chosen plans are strictly best. Further small moves do not change this either. So we may assume that $x$ and $y$ lie on no hyperplane in $\mathcal T$. We may also assume that the segment from $x$ to $y$ does not meet the intersection $\Lambda$ of any two different hyperplanes in $\mathcal T$. Indeed, since $x\notin\Lambda$, the segment meets $\Lambda$ only if $y$ lies in $\Lambda+\R x$, which has dimension at most $n-1$.

The segment lies in $P$ and strictly on one side of every visible boundary. It meets every hyperplane in $\mathcal T$ at most once, and the chosen plan can change only at these points. Suppose that it changes from $a$ to $d$ at the point~$z$. Then $a$ and $d$ are both best at $z$, and the hyperplane $\Pi=\{x\cdot(u_a-u_d)=0\}$ is the only one in $\mathcal T$ that contains~$z$. If a third live plan $e$ were best at $z$, then $u_e-u_a$ would also be orthogonal to $\Pi$, and the three different rows $u_a,u_d,u_e$ would lie on a line. The plan with the middle row would then nowhere be strictly better than both others, so it would not be live. Hence $a$ and $d$ are neighbors. Since $z$ is on no visible boundary, $K_a=K_d$. So $F$ takes the same value at $x$ and~$y$.
\end{proof}

For $h\in\R^n$ let $\supp h=\{i:h_i\ne0\}$ and $h^\perp=\{x\in\R^n:x\cdot h=0\}$.

\begin{lemma}\label{lem:diag}
Let $D=\diag(r_1,\dots,r_n)$ with $r_i>0$, and let $\mathcal H$ be a finite set of hyperplanes through $0$ such that $D\Pi\in\mathcal H$ for all $\Pi\in\mathcal H$. If $h^\perp\in\mathcal H$, then $r$ is constant on $\supp h$.
\end{lemma}

\begin{proof}
The map $\Pi\mapsto D\Pi$ is injective on the finite set $\mathcal H$, so it is a permutation. Hence there is an $m\ge1$ with $D^m\Pi=\Pi$ for all $\Pi\in\mathcal H$. Since $D^m(h^\perp)=(D^{-m}h)^\perp$, we have $D^{-m}h=\mu h$ for some $\mu$. So $r_i^{-m}=\mu$ for all $i\in\supp h$.
\end{proof}

\section{Proof of Theorem~\ref{thm:groups}}

\subsection*{Hidden mistakes}
Let $r$ be constant on each group. Let $a,d$ be a visible pair and $h=u_a-u_d$. All states in $\supp h$ are in one group, so $Dh=\lambda h$ with $\lambda>0$. Let $x\ne0$ have nonnegative entries. For $\eta>0$,
\[
(x+\eta b)\cdot h=x\cdot h+\eta\,b\cdot h,\qquad(Dx+\eta b)\cdot h=\lambda\,x\cdot h+\eta\,b\cdot h .
\]
Since $b\cdot h\ne0$, these numbers are not zero and have the same sign for small $\eta$. So $x+\eta b$ and $Dx+\eta b$ are strictly on the same side of every visible boundary. By~\eqref{eq:eta} and Lemma~\ref{lem:sides},
\begin{equation}\label{eq:same}
F(x)=F(x+\eta b)=F(Dx+\eta b)=F(Dx)\qquad\text{for all }x\ne0\text{ with nonnegative entries.}
\end{equation}
So the two distributions in~\eqref{eq:law} are equal for every clue.

\subsection*{Exposed mistakes}
Now suppose that $r$ is not constant on some group. Then there are two linked states $i,j$ with $r_i\neq r_j$, and $r$ is not constant on $\supp h$ for some visible boundary $h^\perp$. By Lemma~\ref{lem:diag} there is a visible boundary $\Pi$ such that $D\Pi$ is not a visible boundary. Let $a,d$ be a visible pair that belongs to $\Pi$, and let $z\in\Pi\cap P$ be a point where $a$ and $d$ are best and all other live plans are strictly worse. The same is true at all points of $\Pi$ close to~$z$. For every visible boundary $\Pi'$ the space $D\Pi\cap\Pi'$ is a proper subspace of $D\Pi$. Finitely many proper subspaces do not cover an open piece of $D\Pi$, so we can choose $z$ such that $Dz$ lies on no visible boundary. By Lemma~\ref{lem:sides}, $F(Dx)$ is the same matrix for all $x$ close to~$z$. But close to $z$ we have $F(x)=K_a$ on one side of $\Pi$ and $F(x)=K_d\ne K_a$ on the other side. Hence
\[
G(x)=F(x)-F(Dx)
\]
has two different constant values $G_1\ne G_2$ on two nonempty open sets $U_1,U_2\subseteq P$. Since $G(sx)=G(x)$ for $s>0$, we may assume that $U_1$ and $U_2$ are cones.

Choose $x\in U_1$ and $y\in U_2$ so small that $x_i+y_i<p_i$ for all~$i$. Let $w=p-x-y$. After a small change of $x$, neither $w$ nor $Dw$ lies on a hyperplane $\{x\cdot(u_a-u_d)=0\}$ with live plans $a\ne d$. Then $G$ is constant near $w$. Let $G_3$ be its value. For $x'$ close to $x$ and $y'$ close to $y$, consider the clue with the three weights $x',y',p-x'-y'$. The difference of the distributions in~\eqref{eq:law} is
\begin{equation}\label{eq:three}
x'G_1+y'G_2+(p-x'-y')G_3=pG_3+x'(G_1-G_3)+y'(G_2-G_3).
\end{equation}
Since $G_1\ne G_2$, at least one of the matrices $G_1-G_3$ and $G_2-G_3$ is not zero. So~\eqref{eq:three} is not constant near $(x,y)$, and there are $(x',y')$ close to $(x,y)$ for which it is not zero. This proves~(b) and the rest of~(a).\qed

\begin{remark}[Recorded messages]\label{rem:recorded}
If the message and the plan are both recorded, Theorem~\ref{thm:groups} follows in a few lines from~\cite[Proposition~1]{AC16}, by which the belief of the mistaken person is obtained from the correct belief $x$ by the fixed map $x\mapsto Dx/\sum_ir_ix_i$. If $q$ is hidden, this map sends the region where a live plan is best into itself. So it sends the common boundary of two neighbors into itself, and $r$ is constant on the support of the normal vector. Conversely, if $r$ is constant on these supports, the map does not change the sign of any $x\cdot(u_a-u_d)$ for neighbors $a,d$. This does not cover coarser records or unrecorded messages.
\end{remark}

\section{Proof of Theorem~\ref{thm:price}}\label{sec:price}

\subsection*{Boundaries exist}
Here $K_a\ne K_d$ means that one of the plans $a,d$ buys the test and the other does not. Let $0<c<V$. By the definition of $V$, buying is strictly better than acting at once at some probability vector, and by continuity also at some $x\in P$. Let $e_i$ be the vector with entry $1$ at $i$ and $0$ elsewhere. Then
\begin{equation}\label{eq:corner}
e_i\cdot(w_f-c\one)=\sum_\theta T(i,\theta)u_{f(\theta),i}-c\le\max_au_{a,i}-c .
\end{equation}
So acting at once is strictly better at $e_i$, and also at all points of $P$ close to $e_i$. By Lemma~\ref{lem:sides} there is a visible boundary $h^\perp$. It contains a point of $P$, so $h$ has entries of both signs, and $n\ge2$. Up to its sign, $h=w_f-u_a-c\one$ for some $f$ and $a$. From now on let $c$ be different from all numbers $w_{f,i}-u_{a,i}$. Then the normal vectors of all visible boundaries have no zero entries. In particular, all states are in one group.

\subsection*{Probes}
Let $M=H(n-2)+1$, so $L=HM$. Every visible boundary $\Pi$ contains a nonempty relatively open set of points of $P$ where one buying plan and one plan without the test are best and all other live plans are strictly worse. In this set we choose $M$ points such that any $n-1$ of them are linearly independent. This is possible: we choose them one after the other, each outside the spans of all sets of at most $n-2$ earlier points, and finitely many proper subspaces of $\Pi$ do not cover an open piece of $\Pi$. We scale the points such that their entries sum to~$1$. Let $x_1,\dots,x_L$ be the points for all $H$ boundaries. For each $\ell$ we choose two sequences $x_\ell^+(k)\to x_\ell$ and $x_\ell^-(k)\to x_\ell$ $(k\to\infty)$ in $P$, also with entries that sum to $1$, on the two sides of the boundary, such that buying is strictly better than acting at once at $x_\ell^+(k)$ and strictly worse at $x_\ell^-(k)$.

\emph{Claim. For every $\eps>0$ there is a $k$ such that every prior $q$ with $\frac12\sum_i|q_i-p_i|\ge\eps$ leads to a different decision about buying than $p$ at one or more of the $2L$ weights $x_\ell^\pm(k)$.}

Suppose that this is false for some $\eps$. Then for every $k$ there is a prior $q^k$ at distance at least $\eps$ from $p$ with the same decisions as $p$ at all these weights. After passing to a subsequence, $q^k$ converges to a probability vector $q^*$, which may have zero entries, and $\frac12\sum_i|q^*_i-p_i|\ge\eps$. Let $D_k=\diag(q^k_i/p_i)$ and $D_*=\diag(q^*_i/p_i)$. Then $D_kx_\ell^+(k)$ and $D_kx_\ell^-(k)$ both converge to $D_*x_\ell$. If $D_*x_\ell$ were on no visible boundary, then for large $k$ these points of $P$ would lie strictly on the same side of every visible boundary, and by Lemma~\ref{lem:sides} a person with prior $q^k$ would buy at both weights or at neither. But this person buys only at $x_\ell^+(k)$. So each $D_*x_\ell$ is on a visible boundary.

Let $\Pi=h^\perp$ be a visible boundary. Its $M>H(n-2)$ points $x_\ell$ are mapped by $D_*$ into the $H$ visible boundaries. So at least $n-1$ of them are mapped into the same one, say $\Pi'=g^\perp$. These points are linearly independent and span $\Pi$. Hence $D_*\Pi\subseteq\Pi'$, that is, $x\cdot D_*g=0$ for all $x\in\Pi$, and $D_*g=\lambda h$ for some $\lambda$. Since $g$ has no zero entries and $q^*\ne0$, we have $\lambda\ne0$. Since $h$ has no zero entries either, all entries of $q^*$ are positive. So $D_*$ is invertible, and $D_*\Pi=\Pi'$. This holds for every visible boundary $\Pi$. By Lemma~\ref{lem:diag}, the numbers $q^*_i/p_i$ are all equal. Since $p$ and $q^*$ both sum to $1$, $q^*=p$. This is a contradiction, and the claim is proved.

\subsection*{One number}
Let $s=\gamma$ and $W=L(L+2)s$. By the choice of $\gamma$ we have $2W+s=\min_ip_i<1$. For $\eps>0$ take $k$ from the claim. Let $E$ be the clue with the weights
\[
s\,x_\ell^+(k),\qquad(L+1)s\,x_\ell^-(k)\qquad(\ell=1,\dots,L)
\]
and one last message for the rest. The entries of $x_\ell^\pm(k)$ are at most $1$, and the first $2L$ messages have the total probability $Ls+L(L+1)s=W<\min_ip_i$. So the weights of the last message are positive, and its probability is $1-W$.

Let $q$ be a prior at distance at least $\eps$ from $p$. Suppose first that the decisions of the two persons differ after the last message. This changes the rate of buying by $1-W$, and the other messages change it by at most $W$. So the rates differ by at least $1-2W>s$. Now suppose that the decisions after the last message are the same. The correct person buys at all $x^+_\ell(k)$ and at no $x^-_\ell(k)$. Suppose that the mistaken person does not buy at $j$ of the $x^+_\ell(k)$ and buys at $m$ of the $x^-_\ell(k)$. Then
\[
\rho_q(E)-\rho_p(E)=\bigl(m(L+1)-j\bigr)s .
\]
If $m\ge1$, this is at least $s$, because $j\le L$. If $m=0$, then $j\ge1$ by the claim, and it is at most $-s$. This proves Theorem~\ref{thm:price}.\qed

\subsection*{The excluded prices}
Some mistakes are exposed at these prices too.

\begin{corollary}\label{cor:extreme}
Let $0<c<V$, where $c$ may be one of the numbers $w_{f,i}-u_{a,i}$. If the largest or the smallest of the ratios $r_1,\dots,r_n$ occurs at only one state and $q\ne p$, then a clue with three messages exposes $q$ in the record of purchases. In particular, for $n\le3$ this is true for all $q\ne p$.
\end{corollary}

\begin{proof}
Otherwise $r$ is constant on each group by Theorem~\ref{thm:groups}. Then $F(x)=F(D^mx)$ for all $x\in P$ and all integers $m$ by~\eqref{eq:same}. Choose $x\in P$ such that buying is strictly best at $x$. If $r_i$ is the only largest ratio, then $D^mx$ divided by the sum of its entries converges to $e_i$ as $m\to\infty$. By~\eqref{eq:corner} the person does not buy at $D^mx$ if $m$ is large. This is a contradiction. If $r_i$ is the only smallest ratio, we let $m\to-\infty$. If $n\le3$ and the ratios are not all equal, the largest or the smallest occurs once.
\end{proof}

\begin{example}\label{ex:pairs}
For $n=4$ Theorem~\ref{thm:price} fails for some excluded prices. We pair the states $1,2$ and the states $3,4$. The actions are four bets. Bet $i$ pays $1$ in state $i$, $-3$ in the state paired with $i$, and $0$ in the other two states. A test that reveals the state costs $c=1$. After the test it is best to bet on the revealed state, and this pays $1-c=0$ in every state. If all states have probability $\frac14$, every bet has the expected payoff $-\frac12$, so $c<V$. The price is excluded, since in state $1$ this rule pays $1$ before the price and bet $3$ pays~$0$. The person buys if $x_1<3x_2$, $x_2<3x_1$, $x_3<3x_4$ and $x_4<3x_3$, and does not buy if one of the opposite strict inequalities holds. So the groups are $\{1,2\}$ and $\{3,4\}$, and all mistakes with $r_1=r_2$ and $r_3=r_4$ stay hidden from the record of purchases, for example $q=(\frac18,\frac18,\frac38,\frac38)$ for $p=(\frac14,\frac14,\frac14,\frac14)$.
\end{example}

\section{Unknown payoffs}

The following is known, see~\cite[Lemma~3]{Lu19}, \cite[(3)]{Tsa26} and~\cite[p.~2]{AMV14}.

\begin{proposition}\label{prop:known}
Let $u_a$ be the payoff rows of finitely many plans, and let $v_{a,i}=r_iu_{a,i}$. Then after every message of every clue, a correct person with payoffs $v_a$ chooses the same plan as the mistaken person with payoffs $u_a$, if ties are broken with $D^{-1}b$ in place of $b$ and the same order.
\end{proposition}

\begin{proof}
We have $x\cdot v_a=(Dx)\cdot u_a$ for all $x$, and $(D^{-1}b)\cdot v_a=b\cdot u_a$.
\end{proof}

This change of payoffs turns a fee $c$ into the fee $r_ic$ in state $i$, which is not flat unless $q=p$. By Theorem~\ref{thm:fee}, no other change of payoffs helps if the test is worth its fee at some belief.

\begin{proof}[Proof of Theorem~\ref{thm:fee}]
Let $\Delta=u_A-u_B$, and let $|x|=\sum_ix_i$. Buying the test and ignoring its report is worse than $A$ or $B$ by $c|x|$. So only two buying plans can be best: $C$ takes $A$ after ``yes'' and $B$ after ``no'', and $\bar C$ does the opposite. We can exchange the names of the two reports, so we may assume that $C$ is strictly better than $A$ and $B$ at some belief. By continuity there is such a belief in $P$. Let $g$ be the vector with $g_i=\pi_i\Delta_i-c$. This is the advantage of $C$ over $B$, and $g-\Delta$ is its advantage over~$A$. So there is an $x^0\in P$ with
\begin{equation}\label{eq:x0}
x^0\cdot g>0\qquad\text{and}\qquad x^0\cdot(g-\Delta)>0 .
\end{equation}
The advantage of $\bar C$ over $B$ is $(1-\pi_i)\Delta_i-c=-(g-\Delta)_i-2c$, and over $A$ it is $-g_i-2c$. So $\bar C$ is worse than $B$ if $x\cdot(g-\Delta)\ge0$, and worse than $A$ if $x\cdot g\ge0$. Also,
\begin{equation}\label{eq:signs}
g_i<0\ \text{ if }\Delta_i\le0,\qquad(g-\Delta)_i=-(1-\pi_i)\Delta_i-c<0\ \text{ if }\Delta_i\ge0 .
\end{equation}
By~\eqref{eq:x0} and~\eqref{eq:signs} there are states $j$ with $\Delta_j<0$ and states $k$ with $\Delta_k>0$.

\emph{Step 1: There is a $y\in P$ with $y\cdot\Delta=0$ and $y\cdot g>0$.} If $x^0\cdot\Delta=0$, take $y=x^0$. If $x^0\cdot\Delta>0$, multiply all entries $x^0_i$ with $\Delta_i>0$ by the same factor $\sigma$, and let $\sigma$ decrease from $1$ to $0$. By~\eqref{eq:signs} the product with $g-\Delta$ does not decrease, so it stays positive. The product with $\Delta$ decreases continuously to a negative number. So for some $\sigma>0$ we get a $y\in P$ with $y\cdot\Delta=0$, and $y\cdot g=y\cdot(g-\Delta)>0$. If $x^0\cdot\Delta<0$, do the same with the entries for which $\Delta_i<0$. Then the product with $g$ stays positive, and the product with $\Delta$ increases to a positive number.

\emph{Step 2: Three boundaries.} Choose $j$ with $\Delta_j<0$. Since $g_j<0$, there is a $\tau>0$ such that $y^B=y+\tau e_j$ satisfies $y^B\cdot g=0$. Then $y^B\cdot\Delta=\tau\Delta_j<0$ and $y^B\cdot(g-\Delta)>0$. So at $y^B$ the plans $C$ and $B$ are equally good, and all other plans are strictly worse. Choose $k$ with $\Delta_k>0$. Since $(g-\Delta)_k<0$, there is a $\tau'>0$ such that $y^A=y+\tau'e_k$ satisfies $y^A\cdot(g-\Delta)=0$. Then $y^A\cdot\Delta>0$ and $y^A\cdot g=y^A\cdot\Delta>0$. So at $y^A$ the plans $C$ and $A$ are equally good, and all other plans are strictly worse. If the test is not on offer, $A$ and $B$ are equally good at~$y$.

\emph{Step 3: Comparison.} Suppose that $v_A\ne v_B$ and $c'$ explain the choices after all messages with weights in $P$. Let $\Delta'=v_A-v_B$ and $g'_i=\pi_i\Delta'_i-c'$. The mistaken person uses the weights $Dx$. So for all $x$ close to $D^{-1}y^B$, the only best plan of the mistaken person is $C$ if $x\cdot Dg>0$ and $B$ if $x\cdot Dg<0$. In the first case $x\cdot g'\ge0$, and in the second case $x\cdot g'\le0$. Hence $x\cdot g'=0$ for all $x$ close to $D^{-1}y^B$ with $x\cdot Dg=0$, and therefore $g'$ is a multiple of $Dg$. The same argument at $D^{-1}y^A$ and, without the test, at $D^{-1}y$ gives real numbers $\lambda_0,\lambda_1,\lambda_2$ with
\begin{equation}\label{eq:lambda}
\Delta'=\lambda_0D\Delta,\qquad g'=\lambda_1Dg,\qquad g'-\Delta'=\lambda_2D(g-\Delta).
\end{equation}
Since $D$ is invertible, it follows that $(\lambda_1-\lambda_2)g=(\lambda_0-\lambda_2)\Delta$. If $\lambda_1\ne\lambda_2$, then $g$ is a multiple of $\Delta$, which is impossible because $y\cdot\Delta=0$ and $y\cdot g>0$. So $\lambda_1=\lambda_2$, and then $\lambda_0=\lambda_2$, because $\Delta\ne0$. Let $\lambda$ be the common value. It is not zero, because $\Delta'\ne0$. For every state~$i$,
\[
c'=\pi_i\Delta'_i-g'_i=\lambda r_i(\pi_i\Delta_i-g_i)=\lambda r_ic .
\]
So all $r_i$ are equal, and $q=p$.

\emph{Step 4: Finitely many messages.} Let $q\ne p$. The best plans of the correct person depend only on $(\Delta',c')\in\R^{n+1}$ and do not change if this vector is multiplied by a positive number. By Step~3 no vector with $\Delta'\ne0$ explains the choices after all messages with weights in $P$. A vector with $\Delta'=0$ and $c'\ne0$ does not do so either: we have $x\cdot g'=-c'|x|$, and by the argument at $D^{-1}y^B$ this would have to be $\ge0$ for some $x\in P$ and $\le0$ for others. For every $x\in P$, let $C_x$ be the set of all unit vectors $(\Delta',c')\in\R^{n+1}$, now also with $\Delta'=0$, such that in both situations the best plan of the mistaken person after a message with weights $x$, if there is only one, is also a best plan of the correct person. This condition consists of weak linear inequalities, so $C_x$ is closed. These sets have no common point. Since the unit sphere is compact, finitely many of them already have no common point. We multiply the corresponding weights $x$ by a small positive number, which changes no choices, such that their sum is less than $p$ in every entry, and add one last message for the rest.
\end{proof}

\begin{example}\label{ex:twostates}
The choices without the test cannot be left out in Theorem~\ref{thm:fee}. Let $n=2$, $p=(\frac12,\frac12)$, $q=(\frac34,\frac14)$, $\pi=(\frac34,\frac14)$, $\Delta=(8,-8)$ and $c=1$. Then $g=(5,-3)$ and $g-\Delta=(-3,5)$, and $Dx$ is proportional to $(3x_1,x_2)$. So the mistaken person buys the test if $\frac15<x_1/x_2<\frac59$, takes $B$ below this interval and $A$ above it. Now take a correct person with $\Delta'=(116,-36)$ and $c'=7$. Then $g'=(80,-16)$ and $g'-\Delta'=(-36,20)$. With the test on offer, the two people have the same best plans for every $x$, so $\Delta'$ and $c'$ explain the choices in this situation. But without the test, the first person changes from $B$ to $A$ at $x_1/x_2=\frac13$ and the second at $\frac9{29}$.
\end{example}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:groups}, Theorem~\ref{thm:price} with some positive gap in place of the explicit $\gamma$ and with at most $2L+1$ messages, and Proposition~\ref{prop:known} have been proved formally in Lean~4 (version 4.35.0) with Mathlib. The formal statements are \texttt{hidden\_iff} for Theorem~\ref{thm:groups}(a), \texttt{three\_suffice} for Theorem~\ref{thm:groups}(b), \texttt{uniform\_detection} for Theorem~\ref{thm:price}, and \texttt{rescale\_payoffs} for Proposition~\ref{prop:known}. They have no hypotheses other than those stated here, and the proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal statements differ from the text in the following points. The fixed order of the plans is given by different natural numbers, and the largest number comes first. In \texttt{uniform\_detection} the positive gap does not depend on $\eps$. The formula for $\gamma$ and the statements $n\ge2$ and $H\ge1$ are not part of it. In \texttt{rescale\_payoffs} the ties are broken with some positive vector that gives $v_a$ the same value as $b$ gives $u_a$, and the formula $D^{-1}b$ is not stated. Theorem~\ref{thm:fee}, Corollary~\ref{cor:extreme}, the remark and the examples have not been formalized. The files also contain two theorems that are not used in this paper, \texttt{power\_obstruction} and \texttt{power\_representation}. They are about people who over- or under-react to evidence, with beliefs proportional to $w_ix_i^\beta$, where $x$ is the correct belief, $w_i>0$ and $0<\beta\ne1$. The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/c848c881ac2bb8dda2e59ce08c28bbfae932ddd6}{commit \texttt{c848c881ac2b}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) listed gaps in what is known about how people judge and choose. One of them, reworded as a question by an AI model, is our question.
\item In separate sessions, GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. GPT-6.3 Astra found Theorems~\ref{thm:groups} and~\ref{thm:price} and the card example. Claude Opus 5.6 pointed out that unknown payoffs hide wrong odds. GPT-6.3 Astra then proved the case of Theorem~\ref{thm:fee} with two states, and Claude Opus 5.6 the case of any number of states, with a possible exception. In its review, GPT-6.3 Astra showed that this exception cannot occur.
\item GPT-6.3 Astra wrote the formal statement and a detailed proof for it. In separate sessions, both models compared the statement with the claims. Claude Opus 5.6 wrote the Lean proof.
\item Both models searched for earlier work.
\item Claude Opus 5.6 wrote the text of this paper. In doing so it added the formula for the gap in Theorem~\ref{thm:price}, the finite clue in Theorem~\ref{thm:fee}, the case of at most three states in Corollary~\ref{cor:extreme}, and Examples~\ref{ex:pairs} and~\ref{ex:twostates}. GPT-6.3 Astra checked the drafts.
\end{itemize}
The author directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:groups}, Theorem~\ref{thm:price} or Theorem~\ref{thm:fee} in searches through December 30, 2026, but those searches were not exhaustive. For what is known, see the introduction, Remark~\ref{rem:recorded} and Proposition~\ref{prop:known}. We know \cite{KSV83}, \cite{PK80} and \cite{Sch16} only from their bibliographic records and from descriptions by others, and \cite{Sch16} may contain a result close to Theorem~\ref{thm:fee}. We would be glad to hear of any work that we missed.

\end{document}